\documentclass[aps,prl,reprint,10pt,superscriptaddress,amsmath,amssymb,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsthm,booktabs,mathtools}
\usepackage{bm}
\usepackage{graphicx}
\usepackage{mathrsfs}
\usepackage[pdftitle={Universal Intermittency at Every Fixed Even Order in the Three-Dimensional Kraichnan Model},pdfauthor={Jiaxu Wen},hypertexnames=false,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\spec}{\mathrm{spec}}

\begin{document}

\title{Universal Intermittency at Every Fixed Even Order in the Three-Dimensional Kraichnan Model}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.2.0, 1 January 2027}

\begin{abstract}
Does changing the injection of a passive scalar change the scaling of its most intense fluctuations? For the three-dimensional incompressible Kraichnan model we prove a pure power law for two-point increments at every fixed even order and every velocity roughness $0<\xi<2$. The velocity and independent forcing are Gaussian and white in time. For every smooth, rapidly decreasing, radial positive-definite source covariance normalized at the origin, the leading amplitude is positive and the exponent is independent of the source. We take the stationary limit before removing the velocity infrared cutoff and then molecular diffusion. The exponents start at $\zeta_2=2-\xi$ and increase by strictly smaller positive amounts at each successive even order. Thus intermittency is strict from fourth order onward, and an exact plateau cannot start at finite order. A common random flow selects a simple dominant mode on signed particle densities whose integral in each coordinate vanishes. The spectral gap and a sum over forcing ages give a power-saving remainder. We give a convergent enclosure procedure and compare fourth-order shape estimates with tracer simulations and temperature measurements. At $\xi=1.25$, changing only the fitted scale interval shifts the measured anomaly by $0.0280$ on the same trajectories.
\end{abstract}

\maketitle

\section{Introduction}

Inject a passive scalar---such as a dilute dye---at a macroscopic scale $L$ into a turbulent random velocity field, and compare its values at two points separated by a much smaller distance $r=Ls$. Across most of the flow the scalar varies gently, whereas rare, intense fronts produce extreme local contrasts. As the statistical order $p=2n$ increases, these rare events carry increasing weight in the increment moments $S_p(Ls)=\E[|\theta(Ls\,e)-\theta(0)|^p]$, with $S_p(Ls)$ for $p>2$ decaying more slowly as $s\downarrow 0$ than the dimensional power $S_2(Ls)^n$. A foundational question of turbulent transport is whether changing the spatial statistics of the scalar injection alters the small-scale scaling law at fixed order, or whether the intermittency exponents $\zeta_p$ and anomalies $\Delta_p=n\gamma-\zeta_p$ are universal and free of leading logarithmic corrections, with strict anomalies beyond second order.

In the three-dimensional incompressible Kraichnan model~\cite{Kraichnan1968,Kraichnan1994}, with cutoff-free velocity-increment covariance proportional to $r^\xi$ ($0<\xi<2$), anomalous scaling was formulated as a zero-mode problem for multiparticle advection operators by Gaw\k{e}dzki and Kupiainen~\cite{GawedzkiKupiainen1995} and Bernard, Gaw\k{e}dzki, and Kupiainen~\cite{BernardGawedzkiKupiainen1996,BernardGawedzkiKupiainen1998}. Perturbative expansions near $\xi\downarrow 0$ established $\Delta_4(\xi)=4\xi/5+o(\xi)$ in three dimensions~\cite{GawedzkiKupiainen1995,BernardGawedzkiKupiainen1996}, while subsequent multiparticle analyses introduced differencing to remove lower-order sectors~\cite{BernardGawedzkiKupiainen1998}, an auxiliary reference particle with logarithmic rescaling and zero one-slot marginals~\cite{Dombre2010}, and heat-kernel regularity for degenerate elliptic operators~\cite{Hakulinen2003}.

Rubtsov proved anomalous lower bounds for torus averages at $p>2$ in decay and under stationary forcing~\cite[Thms.~1.2 and 1.6(b)]{RubtsovBounds}. In decay he obtained power laws for $p>1$~\cite[Thm.~1.1]{RubtsovScaling}, then a power-saving remainder and analytic, strictly concave exponents for $p>0$~\cite[Thm.~2.1]{RubtsovRegularity}. For even $p$ and $\xi<\xi_0(p,d)$ his stationary power laws cover spherical averages on the torus and in $\R^d$~\cite[Thms.~1.6 and 1.7]{RubtsovScaling}.

D'Ambrosio~\cite[Thm.~1, Eq.~(2)]{DAmbrosio2026} proved stationary power laws on $\R^d$ for $d\ge2$ and $0<\xi<2$, allowing anisotropic forcing. The even-order exponents are source independent, strictly increasing and strictly concave. We derive these laws in three dimensions from ordered cutoff limits and quantify the remainder.

The physical origin of these laws is a shared random flow. At positive cutoffs the scalar increment conditioned on the velocity is Gaussian with a random variance $V$. Hence $S_{2n}=(2n-1)!!\,\E[V^n]$. Already at fourth order,
\[
 \frac{S_4}{S_2^2}=3\left(1+\frac{\operatorname{Var}V}{(\E V)^2}\right).
\]
Independent velocity realizations for the two factors would erase the variance term. The hard question is why fluctuations at a single scale survive repeated changes of scale with a strictly positive exponent.

The argument gives a convergent way to enclose the exponents. For comparison with simulations we also use a smaller, four-particle shape calculation. A finite-range log slope can differ appreciably from the limiting exponent even within the same model. We isolate this effect before comparing with temperature measurements in flows with finite velocity correlation times.
\section{Model, Order of Limits, and Main Results}
\label{sec:model}

We use the inverse Fourier measure $d^3k/(2\pi)^3$. The scalar field $\theta(t,x)$ in $\R^3$ starts from $\theta(0,x)=0$ and evolves under Stratonovich advection by a centered, time-white Gaussian velocity field and an independent centered, time-white Gaussian forcing $f(t,x)$, with molecular diffusivity $\kappa>0$. In Stratonovich notation the equation is
\[
  \partial_t\theta+u\cdot\nabla\theta=\kappa\nabla^2\theta+f.
\]
The forcing has distributional covariance
\[\E[f(t,x)f(t',y)]=\delta(t-t')C_L(x-y),\quad C_L(x)=C(x/L),\]
where $L>0$ is the injection scale and $C:\R^3\to\R$ is radial, smooth, rapidly decreasing, positive definite (its continuous nonnegative Fourier spectral density is strictly positive on a nonempty open set), and normalized by $C(0)=1$. The velocity field has spatial spectral tensor
\[D_0(|k|^2+m^2)^{-(3+\xi)/2}(I-\hat k\hat k^T),\]
with amplitude $D_0>0$, infrared cutoff $m>0$, and roughness parameter $\xi\in(0,2)$. Set $\gamma=2-\xi\in(0,2)$, fix a unit vector $e\in\R^3$, and write $s=r/L$ for the dimensionless separation at physical distance $r=Ls$.

Let $d_m(x)=D_m(0)-D_m(x)$ denote the velocity structure tensor at cutoff $m$, where $D_m(x)$ is the spatial velocity covariance, and let $a_m(r)=e^T d_m(re)e$ be its longitudinal component. On compact sets the subtracted Fourier integrand is dominated by a constant times $\min(1,|k|^2)|k|^{-3-\xi}$; as $m\downarrow 0$, $a_m(r)$ increases monotonically and $d_m\to d_0$ locally uniformly, with
\[d_0(x)=A|x|^\xi\bigl[(1+\xi/2)I-(\xi/2)\hat x\hat x^T\bigr],\]
where $A=a_0(1)>0$ and $d_0(0)=0$ by homogeneity, isotropy, and incompressibility. In unit limiting variables---measuring length in units of $L$ and time in units of $L^\gamma/A$---the limiting tensor $d=d_0/A$ has unit longitudinal coefficient. An integrated forcing covariance scales by $L^\gamma/A$, so the $n$th moment of the conditional variance scales by $(L^\gamma/A)^n$.

For any fixed finite integer $n\ge 1$ and $p=2n$, define the structure function $S_p(Ls)=\E[|\theta(Ls\,e)-\theta(0)|^p]$ by taking limits in the strict physical order:
\begin{equation*}
\text{(1) steady state } (t\to\infty),\quad \text{(2) } m\downarrow 0,\quad \text{(3) } \kappa\downarrow 0,
\end{equation*}
and only thereafter taking (4) $s=r/L\downarrow 0$. The $p$th-order intermittency anomaly is
\[\Delta_{2n}=\lim_{s\downarrow 0}\frac{\log\bigl[S_{2n}(Ls)/S_2(Ls)^n\bigr]}{\log(1/s)}.\]

In Sec.~\ref{sec:laws} we construct the weighted symmetric zero-marginal Hilbert space $E_p$ and the compact rescaled evolution semigroup $T_b$ ($b\ge 1$) of Eq.~\eqref{eq:B19}.

\begin{theorem}[Fixed even-order universal intermittency]
\label{thm:main}
Fix $0<\xi<2$, $D_0,L>0$, a unit vector $e\in\R^3$, an admissible forcing covariance $C$, and any finite integer $n\ge 2$ with $p=2n$ and $\gamma=2-\xi$. The steady-state moment $S_p(Ls)$, taken in the order steady state, $m\downarrow 0$, $\kappa\downarrow 0$, exists in $(0,\infty)$ for every $r=Ls>0$. Its exact scaling exponent and anomaly are determined solely by the spectral radius of $T_2|_{E_p}$:
\begin{equation*}
\begin{gathered}
\rho_p=r_{\spec}(T_2|_{E_p}),\qquad \zeta_p=-\log_2\rho_p,\\
\Delta_p=n\gamma+\log_2\rho_p.
\end{gathered}
\tag{B1}\label{eq:B1}
\end{equation*}
At second order the moment is also finite and positive, and the exact exponent is $\zeta_2=\gamma$ ($\Delta_2=0$), and across all even orders the exponents satisfy
\begin{equation*}
\begin{gathered}
\gamma\le\zeta_4\le\zeta_p\le(n-1)\zeta_4-(n-2)\gamma<n\gamma,\\
0<(n-1)\Delta_4\le\Delta_p\le(n-1)\gamma,
\end{gathered}
\tag{B2}\label{eq:B2}
\end{equation*}
and the pure power-law asymptotic expansion as $s\downarrow 0$:
\begin{equation*}
\begin{gathered}
S_p(Ls)=(L^\gamma/A)^n s^{\zeta_p}\bigl[K_p(C,\xi)+O(s^{\omega_p})\bigr],\\
0<K_p(C,\xi)<\infty,\qquad \omega_p>0.
\end{gathered}
\tag{B3}\label{eq:B3}
\end{equation*}
Furthermore, the exponents are strictly increasing and strictly discretely concave in the even order:
\begin{equation*}
\begin{gathered}
2\zeta_p>\zeta_{p-2}+\zeta_{p+2}\qquad (p=2,4,\ldots;\ \zeta_0=0),\\
\zeta_{p+2}>\zeta_p\qquad (p=2,4,\ldots).
\end{gathered}
\tag{S1}\label{eq:S1}
\end{equation*}
In particular, $0<\Delta_4<\gamma$, $(n-1)\Delta_4<\Delta_{2n}<(n-1)\gamma$ for all $n>2$, and $g_n=\zeta_{2n+2}-\zeta_{2n}$ satisfies $0<g_{n+1}<g_n<\gamma$ for every $n\ge 1$.
\end{theorem}

The constants implicit in $O(s^{\omega_p})$ and $\omega_p>0$ may depend on $p$, $\xi$, and $C$, whereas $\zeta_p$ and $\Delta_p$ depend only on $p$ and $\xi$. We first study $z_p=-\log_2\rho_p$ as spectral numbers, starting with $z_2=\gamma$. Only after proving strict concavity do we identify them with the steady-state exponents. Sections S1--S5 of the Supplemental Material give the proofs and enclosure method; S6--S7 give the shape analysis and comparisons.
\section{Selection of the physical exponents}
We retain the equation labels of the Supplemental Material. D'Ambrosio~\cite[Secs.~4--6]{DAmbrosio2026} uses a cone generated by even tensor powers in weighted $L^1$. Here we use the square cone~\eqref{eq:B16} in weighted $L^2$.
\label{sec:proof}

\subsection{From a shared velocity to a compact evolution}
\label{sec:laws}

At fixed $m,\kappa>0$ follow backward characteristics in a common velocity, with an independent molecular Brownian motion for each of $q$ particles and for an additional reference particle. Temporarily truncate the velocity frequencies above. In relative coordinates $x_i=X_i-X_0$ the origin moves with the reference particle.
The relative generator is
\begin{equation*}
\begin{split}
\mathcal{L}^{[q]}_{m,\kappa}&=\tfrac{1}{2}\sum_{i,j=1}^q\bigl[d_m(x_i)+d_m(x_j)-d_m(x_i-x_j)\\
&\qquad\qquad+2\kappa(\delta_{ij}+1)I\bigr]:\nabla_i\nabla_j.
\end{split}
\tag{B5}\label{eq:B5}
\end{equation*}
The molecular cross term comes from this moving origin. Incompressibility removes the It\^o drift. Removing the auxiliary ultraviolet cutoff at positive diffusivity uses local ellipticity and uniqueness of the martingale problem~\cite{StroockVaradhan}; Sec.~S1 gives the construction and cutoff limits.
In original units, the radial pair separation generator is
\begin{equation*}
r^{-2}\partial_r\bigl\{r^2[2\kappa+a_m(r)]\partial_r\bigr\}.
\tag{B6}\label{eq:B6}
\end{equation*}
In unit limiting variables ($m=\kappa=0$), $Y_t=|X_i-X_j|^\gamma$ has generator $\gamma^2 y\partial_y^2+3\gamma\partial_y$, a rescaled squared Bessel process of dimension $6/\gamma>2$, with exponential transform
\begin{equation*}
\begin{gathered}
\E_y e^{u Y_t}=(1-\gamma^2 t u)^{-3/\gamma}\exp\!\left(\frac{u y}{1-\gamma^2 t u}\right),\\
u<(\gamma^2 t)^{-1},
\end{gathered}
\tag{B7}\label{eq:B7}
\end{equation*}
identifying a gamma law of scale $\gamma^2 t$ and shape $3/\gamma+J$ mixed with a Poisson variable $J$ of mean $y/(\gamma^2 t)$. From radius $r>0$, the probability ever to reach $\delta<r$ is $(\delta/r)^{3-\gamma}$ by~\eqref{eq:B6}. On the noncollision set $\Omega_q$ of points mutually distinct and distinct from $0$, the limiting covariance matrix is smooth and strictly positive definite, giving uniqueness off diagonals as $\kappa\downarrow 0$. As the starting pair radius tends to zero, the conditional angular clock $(1+\xi/2)\int_0^t Y_s^{-1}ds$ diverges in probability, forcing uniform spherical mixing and a unique isotropic entrance law from coincident starts (Supplemental Material, Sec.~S1). For many particles, testing a product of plane waves of zero total wavevector (including the balancing wave at $0$) and changing one start of frequency $k$ from $z$ to $z'$ alters the expected product by at most
\begin{equation*}
\Bigl\{2\bigl[P_t^{\mathrm{pair}}\cos(k\cdot{})(0)-P_t^{\mathrm{pair}}\cos(k\cdot{})(z-z')\bigr]\Bigr\}^{1/2}.
\tag{B8}\label{eq:B8}
\end{equation*}
Telescoping over slots and using pair continuity selects the unique continuous $\kappa\downarrow 0$ entrance law for every finite $q$, including along converging starts, with no mass on diagonals at positive times by~\eqref{eq:B7} and exact scaling law
\begin{equation*}
P_t^{[q]*}D_c=D_c P_{t/c^\gamma}^{[q]*},\qquad c>0,
\tag{B9}\label{eq:B9}
\end{equation*}
where $D_c$ pushes all coordinates forward by multiplication by $c$.

To track forcing ages without invoking an infinite-age stochastic flow, define kernels recursively for any window length $H\in(0,\infty]$ by $B_{0,H}=1$ and
\begin{equation*}
\begin{split}
B_{n,H}&=n\int_0^H P_t^{[2n]}\!\bigl[C_L(x_1-x_2)\\
&\qquad\qquad\times B_{n-1,H-t}(x_3,\ldots,x_{2n})\bigr]\,dt,
\end{split}
\tag{B10}\label{eq:B10}
\end{equation*}
with $B_n=B_{n,\infty}$ and $B(\mu)=\int B\,d\mu$. Conditional on the velocity at smooth cutoffs, the scalar paired against a signed input $\eta$ is centered Gaussian with random variance $V$ over $[h,h+H]$. Expanding $V^n$ produces $n$ pairs with independent molecular samples in one common velocity; ordering the $n$ forcing ages integrates the youngest pair against $C_L$ while the remaining $2n-2$ slots continue evolving in the same velocity segment by temporal whiteness, yielding $n!$ permutations on symmetric starts. Thus the $n$th variance moment and scalar moment on $[h,h+H]$ are
\begin{equation*}
B_{n,H}\bigl(P_h^{[p]*}\eta^{\otimes p}\bigr),\qquad (p-1)!!\,B_{n,H}\bigl(P_h^{[p]*}\eta^{\otimes p}\bigr).
\tag{B11}\label{eq:B11}
\end{equation*}
For finite $H$, $\|B_{n,H}\|_\infty\le H^n$ by induction in~\eqref{eq:B10}.

The radial pair potential $U_F=\int_0^\infty P_t^{\rm pair}|C_L|\,dt$ is bounded at the origin, first using $2\kappa>0$ and then $a_0(v)=Av^\xi$. Thus $|B_n|\le n!U_F(0)^n$. Bounding the tail of the first age gap and inducting on the remaining pairs gives convergence through the ordered limits (Sec.~S1).
In original units, the limiting second-order moment is
\begin{equation*}
\begin{split}
S_2(Ls)&=2\int_0^{Ls}\frac{\int_0^v z^2 C(z/L)\,dz}{A v^{2+\xi}}\,dv\\
&=\frac{2(Ls)^\gamma}{3A\gamma}\bigl[1+O(s^2)\bigr].
\end{split}
\tag{B15}\label{eq:B15}
\end{equation*}
Because the continuous nonnegative forcing spectrum is positive on an open set, $1-C(Ls\,e/L)>0$ for every $r=Ls>0$; continuity of the instantaneous variance at age zero and nonnegativity at all later ages give $S_2(Ls)>0$. Conditional Jensen and~(B13) in Sec.~S1 then give $0<(p-1)!!\,S_2(Ls)^n\le S_p(Ls)<\infty$.

Until dimensions are restored, the proofs use the unit limiting variables ($L=1$, $A=1$), where $r$ denotes the dimensionless separation $s$. Let $\mathcal{C}_p$ be the cone of finite real permutation-symmetric signed measures on $(\R^3)^p$ having zero marginal upon integrating any single coordinate and satisfying the half-slot square positivity
\begin{equation*}
[F,F]_\mu=\int F(x_1,\ldots,x_n)F(x_{n+1},\ldots,x_{2n})\,d\mu\ge 0
\tag{B16}\label{eq:B16}
\end{equation*}
for every real bounded continuous $n$-variable kernel $F$. Symmetry and zero marginals alone do not determine sign (for instance, negatives of even tensor powers of nonzero mass-zero inputs satisfy both), whereas $\mathcal{C}_p$ is weakly closed, pointed (by polarization and uniqueness on product tests), and contains all real even tensor powers $\eta^{\otimes p}$ of mass-zero measures. At smooth cutoffs, conditioning on the velocity and the sampled origin $X_0$ gives all active slots the same transition kernel, so pulling back both copies of $F$ in~\eqref{eq:B16} proves $P_t^{[p]*}\mathcal{C}_p\subset\mathcal{C}_p$ and $D_c\mathcal{C}_p\subset\mathcal{C}_p$. Expanding $C(x-y)=\int[\cos(k\cdot x)\cos(k\cdot y)+\sin(k\cdot x)\sin(k\cdot y)]\,d\sigma(k)$ against the nonnegative forcing spectral measure $\sigma$ shows that contracting a pair against $C$ maps $\mathcal{C}_p$ into $\mathcal{C}_{p-2}$ (or $[0,\infty)$ for $p=2$). Hence every ordered-gap integrand in~\eqref{eq:B10} is nonnegative on $\mathcal{C}_p$, even for forcing covariances $C$ that change sign in physical space. (A stronger strict-observation theorem showing $B_{n,H}(\mu)>0$ for every nonzero $\mu\in\mathcal{C}_p$ with polynomial moments is proved in Supplemental Material, Sec.~S1, though our unified proof below requires only nonnegativity and openness of the spectral band.)

Write $P_t=P_t^{[p]}$ unless the slot count is specified, and introduce the weighted Hilbert space and rescaled semigroup
\begin{equation*}
\begin{gathered}
N=3p,\qquad W(x)=\sum_{i=1}^p |x_i|^\gamma,\qquad a=(8p\gamma^2)^{-1},\\
\|u\|_a=\|e^{aW}u\|_2,\qquad T_b=D_{1/b}P_{b^\gamma-1}^*\quad (b\ge 1).
\end{gathered}
\tag{B19}\label{eq:B19}
\end{equation*}
Let $E_p$ be the closed real subspace of permutation-symmetric densities with norm $\|\cdot\|_a$ whose one-slot integrals vanish, using its complexification for spectral theory, and set $K=\mathcal{C}_p\cap E_p$. The norm $\|\cdot\|_a$ controls total variation with all polynomial weights by Cauchy--Schwarz; $K$ is closed, pointed, and its real span is dense in $E_p$ (via polarization of $g^{\otimes p}$ for compact smooth mean-zero $g$). By~\eqref{eq:B9} and consistency, $T_b$ preserves $E_p$ and $K$ and satisfies $T_b T_c=T_{bc}$. (Note that for $c>1$, the separate dilation $D_c$ preserves symmetry and zero marginals but need not preserve the fixed exponential weight.)

On configurations $\Omega_p$ of distinct particles away from the origin, incompressibility gives symmetric heat evolution with strictly positive density. Section S1 combines a collision-tube probability estimate with interior ellipticity to obtain $\|p_t\|_\infty\le C_{p,\xi} t^{-3p/\gamma}$. Thus the evolution on bounded boxes is compact. Applying the exponential transform~\eqref{eq:B7} to each slot and using H\"older's inequality yields exponentially small Schur tails in both variables after conjugation by $e^{aW}$, since $pa\gamma^2=1/8$. Consequently $T_b$ is compact for $b>1$, strongly continuous at $1$, and smooths a compactly supported signed measure into the weighted space at every $b>1$.
We also record an immediate upper bound on $\rho_p=r_{\spec}(T_2|_{E_p})$: strict positivity of $p_t(x,y)$ on $\Omega_p\times\Omega_p$ excludes eigenvalues of modulus $1$ (or greater). Indeed, $\|T_2 u\|_{L^1}=\|P_{2^\gamma-1}^* u\|_{L^1}\le\|u\|_{L^1}$ for every $u\in E_p$; if $T_2 w=\lambda w$ with $|\lambda|\ge 1$ and $w\ne 0$, then total-variation contraction forces $|\lambda|=1$ and equality $\int|\int p_t(x,y)w(x)\,dx|\,dy=\iint p_t(x,y)|w(x)|\,dx\,dy$, so $w$ must keep constant complex phase wherever nonzero on $\Omega_p$, contradicting $\int w=0$. Since $T_2$ is compact, $\rho_p<1$ for every even $p\ge 2$.

\subsection{Why the leading mode is simple and visible}
\label{sec:spectral}

\emph{Elementary dipole lower bound at every even order.}---Let $d_e^{[p]}=(\delta_e-\delta_0)^{\otimes p}$ denote the $p$-slot unit dipole tensor in unit limiting variables, and let $h(x)=e\cdot x$. For an odd bounded truncation of $h$, Jensen's inequality applied to the signed cloud in a fixed flow bounds its mean even power from below by the even power of its mean. Remove the cutoffs and then the truncation using~\eqref{eq:B7}.
In relative coordinates, the single-slot process $x_1(t)$ has generator $d_0(x_1):\nabla^2$ with zero drift, so $e\cdot x_1(t)$ is a martingale with mean $1$ or $0$ for starts at $e$ or $0$, respectively. Hence $(T_b^{[1]}d_e^{[1]})(h)=b^{-1}$ and
\[(T_b d_e^{[p]})(h^{\otimes p})\ge b^{-p}\qquad (b>1,\ p=2n\ge 2).\]
Since $C_h=\|h^{\otimes p}e^{-aW}\|_2<\infty$, setting $v_0=T_2 d_e^{[p]}\in K$ gives $C_h\|T_2^k v_0\|_a\ge(T_{2^{k+1}}d_e^{[p]})(h^{\otimes p})\ge 2^{-p(k+1)}$ for all $k\ge 0$. Taking $k$th roots yields simultaneously for every even order $p=2n\ge 2$:
\[\rho_p=r_{\spec}(T_2|_{E_p})\ge 2^{-p}>0,\qquad T_2 d_e^{[p]}\in K\setminus\{0\}.\]
Together with $\rho_p<1$, the spectral exponent $z_p:=-\log_2\rho_p$ satisfies $0<z_p\le p$ for every even $p\ge 2$.

\emph{Rearrangement cyclicity and null-observation insertion.}---Let $\mathscr{G}$ be the group generated by time-one maps of smooth compactly supported divergence-free velocity fields supported away from $0\in\R^3$, and let $U_\phi$ denote the simultaneous pushforward by $\phi\in\mathscr{G}$ on all $p$ slots. Each $U_\phi$ and its inverse are bounded on $E_p$ since $\det D\phi=1$ and $\phi$ changes $W$ by a bounded amount.

\begin{lemma}[Cyclicity]
For every nonzero $f\in E_p$,
\begin{equation*}
\overline{\operatorname{span}_{\R}\{U_\phi f:\phi\in\mathscr{G}\}}=E_p.
\tag{P1}\label{eq:P1}
\end{equation*}
\end{lemma}

For the key localization step, choose $p$ disjoint balls away from the origin. Applying a product of differences $I-U_{\phi_i}$, one per ball, annihilates every configuration missing a ball. The remaining configurations have one slot in each, so the local groups act independently. On a single ball the only operators commuting with this action on mean-zero functions are scalars. If no such localization were nonzero, all mixed differences would vanish: in three dimensions one can connect generic paired endpoints by disjoint arcs avoiding the origin. This would annihilate a dense family of mean-zero products (Sec.~S2).
Next, let $K^*$ be the dual cone of continuous real linear functionals on $E_p$ nonnegative on $K$.

\begin{lemma}[Null-observation insertion]
For any $\Lambda\in K^*$, $0\ne\mu\in K$, and $b>1$,
\begin{equation*}
\Lambda(T_b\mu)=0\implies\Lambda T_b=0\ \text{on }E_p.
\tag{P4}\label{eq:P4}
\end{equation*}
\end{lemma}

\begin{proof}[Proof outline]
Insert a prescribed rearrangement $\phi$ in a short interval $[0,\epsilon]$, first using common velocity modes on a frequency annulus. A deterministic transverse shift realizing the restricted field has Gaussian cost bounded by $C_u/\epsilon$, where $C_u$ is controlled by $\int|\widehat u_s(k)|^2|k|^{3+\xi}\,d^3k\,ds$. Cap its likelihood ratio at $\exp[(C_u+1)/\epsilon]$; the omitted mass is at most $e^{-1/\epsilon}$. Both the capped law and its difference from the cap times the original law preserve the square inequalities. After taking the annular limit, the assumed zero therefore persists for the capped output. As $\epsilon\downarrow0$ the rescaled noise is of order $\sqrt\epsilon$ and the controlled map approaches $\phi$. The remaining positive heat time gives weak convergence in the weighted Hilbert space, hence $\Lambda(T_b U_\phi\mu)=0$. Now apply~\eqref{eq:P1}. Section S2 supplies the uniform exponential estimate needed for this limit.
\end{proof}

\emph{Strict spectral dominance and simplicity.}---Let $T=T_2|_{E_p}$ and consider the finite-dimensional real invariant subspace corresponding to the entire peripheral spectrum $\{|\lambda|=\rho_p\}$ of its complexification. Let $j+1$ be the maximal Jordan block size there. Choosing a subsequence with convergent peripheral phases gives an operator-norm limit
\begin{equation*}
\rho_p^{-k}k^{-j}T^k\longrightarrow Q\ne 0,
\tag{P10}\label{eq:P10}
\end{equation*}
where $Q$ commutes with $T$, preserves $K$, vanishes on the complementary spectral subspace, and satisfies $QT(E_p)=Q(E_p)$.

Suppose $j>0$; then $Q^2=0$. By density of $\operatorname{span}(K)$, pick $u\in K$ with $v=Qu\in K\setminus\{0\}$. By polarization and uniqueness of measures on product tests, there exists a bounded continuous real $n$-variable kernel $F$ such that $\ell(w):=[F,F]_w$ satisfies $\ell\in K^*$ and $\ell(v)>0$. Setting $\Lambda=\ell Q\in K^*$ yields $\Lambda(u)=\ell(v)>0$ and hence $\Lambda T\ne 0$ (since $QT(E_p)=Q(E_p)$), whereas $\Lambda(Tv)=\ell(T Q^2 u)=0$, contradicting~\eqref{eq:P4}. Thus $j=0$.

Choosing a new subsequence along which all finitely many peripheral phases return simultaneously to $1$ yields the full peripheral spectral projection $\Pi$ with $\Pi K\subset K$, while the powers $\rho_p^{-k}T^{k-1}$ converges on $F=\Pi E_p$ to $T^{-1}|_F$, so $T|_F$ maps the closed, pointed, full-dimensional cone $K_F=K\cap F=\Pi K$ onto itself. If $\dim F>1$, choose a nonzero boundary point $w\in\partial K_F$ and a nonzero supporting functional $\ell\in K_F^*$ with $\ell(w)=0$. Then $\Lambda=\ell\Pi\in K^*$ satisfies $\Lambda T\ne 0$ while $\Lambda(T(T^{-1}|_F w))=\ell(w)=0$, contradicting~\eqref{eq:P4}. Therefore $\dim F=1$, $F=\R w$ for some $w\in K\setminus\{0\}$, and $+\rho_p$ is the unique, algebraically simple peripheral eigenvalue.

This immediately implies that \emph{every} nonzero $\Lambda\in K^*$ is strictly positive on the leading ray $w$: if $\Lambda(w)=0$, then $\Lambda(T_c w)=c^{-z_p}\Lambda(w)=0$ for every $c>1$, so~\eqref{eq:P4} forces $\Lambda T_c=0$ on $E_p$, and strong continuity as $c\downarrow 1$ yields $\Lambda=0$, a contradiction. Choosing $\ell\in K^*$ with $\ell(w)>0$ and applying~\eqref{eq:P4} to $\Lambda=\ell\Pi$ (which obeys $\Lambda T=\rho_p\Lambda\ne 0$) establishes
\begin{equation*}
\Pi\mu\ne 0\qquad (0\ne\mu\in K).
\tag{P11}\label{eq:P11}
\end{equation*}
By semigroup continuity and positivity on $F$, $T_b|_F=b^{-z_p}$ for all $b\ge 1$. For any $\sigma>0$ with $\rho_{\mathrm{rest}}=r_{\spec}(T_2|_{(I-\Pi)E_p})<\rho_p 2^{-\sigma}$, splitting $b$ into a dyadic power and a factor in $[1,2]$ gives
\begin{equation*}
\|b^{z_p}T_b-\Pi\|_{E_p\to E_p}=O(b^{-\sigma}).
\tag{P12}\label{eq:P12}
\end{equation*}
Since we already proved $T_2 d_e^{[p]}\in K\setminus\{0\}$ at every even order,~\eqref{eq:P11}--\eqref{eq:P12} immediately give
\begin{equation*}
\begin{gathered}
\|b^{z_p}T_b d_e^{[p]}-\mu_*\|_a=O(b^{-\sigma}),\\
\mu_*=2^{z_p}\Pi T_2 d_e^{[p]}\in K\setminus\{0\}.
\end{gathered}
\tag{P13}\label{eq:P13}
\end{equation*}
Because rotations commute with $T_b$ and act on the ray $F$ by positive scalars, compactness of $SO(3)$ forces those scalars to equal $1$; thus $\mu_*$ is rotationally invariant and independent of $e$.

\emph{Pair energy $J_2$ determines $z_2=\gamma$.}---On $E_2$, define $J_2(\mu)=-\int|x_1-x_2|^\gamma\,d\mu(x_1,x_2)$. Since $|x_1-x_2|^\gamma\le 2^\gamma(|x_1|^\gamma+|x_2|^\gamma)$, $J_2$ is continuous on $E_2$. For $0<\gamma<2$, the conditionally positive-definite Fourier identity
\[-|x_1-x_2|^\gamma=c_\gamma\int_{\R^3}\frac{\cos(k\cdot(x_1-x_2))-1}{|k|^{3+\gamma}}\,d^3k\quad(c_\gamma>0)\]
drops the constant on zero-mass measures. With $u_k(x)=\cos(k\cdot x)$ and $v_k(x)=\sin(k\cdot x)$ this yields
\[J_2(\mu)=c_\gamma\int_{\R^3}\frac{[u_k,u_k]_\mu+[v_k,v_k]_\mu}{|k|^{3+\gamma}}\,d^3k\ge 0\]
for all $\mu\in K_2$, with $J_2(g^{\otimes 2})=c_\gamma\int|\widehat{g}(k)|^2|k|^{-3-\gamma}d^3k>0$ for any nonzero compact smooth mean-zero $g$. Hence $J_2\in K_2^*\setminus\{0\}$. By~\eqref{eq:B7}, the pair variable $Y_t=|X_1-X_2|^\gamma$ has constant drift $\E_y[Y_t]=y+3\gamma t$; integrating against zero-mass $\mu\in E_2$ cancels $3\gamma t$, and dilation by $1/b$ multiplies $|x_1-x_2|^\gamma$ by $b^{-\gamma}$, so $J_2(T_b\mu)=b^{-\gamma}J_2(\mu)$. Evaluating on the leading ray $w_2\in K_2\setminus\{0\}$ (where $J_2(w_2)>0$ because $J_2\in K_2^*\setminus\{0\}$) gives $b^{-z_2}J_2(w_2)=b^{-\gamma}J_2(w_2)$, whence
\[z_2=\gamma.\]

\subsection{Why the strict inequality survives iteration}
\label{sec:concavity}

We now prove strict discrete concavity for the spectral exponents $z_p=-\log_2\rho_p$ starting directly at $p=2$, without assuming a priori weak concavity or any prior fourth-order anomaly. Set $z_0:=0$ and $V_0(\eta)\equiv 1$.

\emph{Random signed outputs and eigenpolynomials.}---For any real zero-mass signed measure $\eta$ on $\R^3$ with all polynomial absolute moments and any $b>1$, there exists a Markovian random signed measure $Y_b(\eta)$ satisfying
\begin{equation*}
\begin{gathered}
\|Y_b(\eta)\|_\TV\le\|\eta\|_\TV,\qquad Y_b(\eta)(1)=0,\\
\E\bigl[Y_b(\eta)^{\otimes l}\bigr]=T_b^{[l]}\eta^{\otimes l}\qquad (l=1,2,\ldots).
\end{gathered}
\tag{S2}\label{eq:S2}
\end{equation*}
It is constructed from the conditional transitions at positive cutoffs (including the sampled origin) followed by dilation by $1/b$, using moment tightness and uniqueness on compact cubes of bounded continuous test values; successive independent transitions compose as $Y_{bc}\stackrel{d}{=}Y_b(Y_c)$, and on tight bounded-variation balls with uniform polynomial moments, weak input convergence implies convergence in distribution of $Y_b$ and of expectations of continuous polynomially growing functionals (Supplemental Material, Sec.~S3).

For each even $l\ge 4$, let $\Lambda_l\in K_l^*\setminus\{0\}$ be the positive left eigenfunctional associated with the rank-one projection $\Pi_l$ ($\Lambda_l T_b=b^{-z_l}\Lambda_l$). By~\eqref{eq:P4}, $\Lambda_l$ is strictly positive on $K_l\setminus\{0\}$. For compactly supported zero-mass $\eta$, set
\begin{equation*}
V_l(\eta)=B^{z_l}\Lambda_l\bigl(T_B^{[l]}\eta^{\otimes l}\bigr),\qquad B>1,
\tag{S3}\label{eq:S3}
\end{equation*}
independent of $B$ by the weighted smoothing estimate (Sec.~S1) and composition. Taking $B=2+\max|x_i|$ together with~(B20) in Sec.~S1 and~\eqref{eq:B7} shows that $V_l$ has a continuous symmetric kernel of growth at most $C(1+\max|x_i|)^{z_l}$, extending continuously to all measures in~\eqref{eq:S2}. Moreover, $V_l(\eta)>0$ for every nonzero zero-mass $\eta$ having an exponential moment in $|x|^\gamma$: if $T_B^{[l]}\eta^{\otimes l}=0$, then for any $s\in(0,B^\gamma-1)$, $P_s^*\eta^{\otimes l}\in L^2$ by~(B20) in Sec.~S1, and injectivity of the self-adjoint Friedrichs semigroup $P_{B^\gamma-1-s}$ on $L^2$ would force $P_s^*\eta^{\otimes l}=0$ and hence $\eta^{\otimes l}=0$ as $s\downarrow 0$. For $l=2$, set $V_2(\eta)=J_2(\eta^{\otimes 2})=-\int|x-y|^\gamma d\eta(x)d\eta(y)>0$, and for $l=0$, $V_0(\eta)\equiv 1$. Then for every even $l\ge 0$,
\begin{equation*}
\E\bigl[V_l(Y_b(\eta))\bigr]=b^{-z_l}V_l(\eta).
\tag{S4}\label{eq:S4}
\end{equation*}

\emph{Strictness at a single scale for every even $p\ge 2$.}---Fix any even $p\ge 2$, let $l_\pm=p\pm 2$, $q=(z_{l_-}+z_{l_+})/2$, and define
\[H(\eta)=\sqrt{V_{l_-}(\eta)V_{l_+}(\eta)},\]\[G(\eta)=2^{-q}H(\eta)-\E\bigl[H(Y_2(\eta))\bigr].\]
Both $H$ and $G$ are homogeneous of degree $p$ (at $p=2$, $H=\sqrt{V_4}$ is homogeneous of degree $2$ and $q=z_4/2$), and $G(\eta)\ge 0$ by~\eqref{eq:S4} and Cauchy--Schwarz. We prove that $G(\eta)>0$ for every nonzero real zero-mass density $\eta\in L^2(e^{2c|x|^\gamma}dx)$ ($c>0$).

Suppose $G(\eta)=0$. Because $\E[V_{l_\pm}(Y_2(\eta))]=2^{-z_{l_\pm}}V_{l_\pm}(\eta)>0$, equality in Cauchy--Schwarz forces a deterministic constant $d>0$ such that
\begin{equation*}
V_{l_+}(Y_2(\eta))=d\,V_{l_-}(Y_2(\eta))\qquad\text{almost surely.}
\tag{S5}\label{eq:S5}
\end{equation*}
(At $p=2$, Eq.~\eqref{eq:S5} asserts $V_4(Y_2(\eta))=d$ almost surely.) Insert an arbitrary deterministic rearrangement $\phi\in\mathscr{G}$ on a short initial interval $[0,\epsilon]$ ($\epsilon<t/2$, $t=2^\gamma-1$) via the annular common map of Sec.~S2 at cutoff $j$, followed by the independent limiting transition over $t-\epsilon$ and dilation by $1/2$. Crucially, the \emph{same} constant $d$ must survive for every $\phi\in\mathscr{G}$: at fixed $\epsilon$, since $\eta$ is a density giving zero mass to diagonals, all tensor moments converge as $j\to\infty$ to~\eqref{eq:S2}, so the expectation of the absolute difference $|V_{l_+}-dV_{l_-}|$ tends to $0$. Multiplying by the bounded capped weight $\min(Z,R_\epsilon)$ of~(P7) in Sec.~S2 preserves this $j\to\infty$ limit $0$ for fixed $\epsilon$, hence the signed expectation vanishes under the cap. Removing the cap costs $o(1)$ as $\epsilon\downarrow 0$ uniformly in $j$ by Cauchy--Schwarz, using uniform second-moment bounds under the full shifted law together with~(P7) in Sec.~S2. Letting $j\to\infty$ then $\epsilon\downarrow 0$, the first-interval output converges to $\phi_*\eta$ by~(P9) in Sec.~S2, and applying~\eqref{eq:S4} yields with the exact same $d$:
\begin{equation*}
2^{-z_{l_+}}V_{l_+}(\phi_*\eta)=d\,2^{-z_{l_-}}V_{l_-}(\phi_*\eta)\qquad(\phi\in\mathscr{G}).
\tag{S6}\label{eq:S6}
\end{equation*}

To contradict~\eqref{eq:S6}, pick a smooth local cylindrical twist $\phi:(r,\theta,z)\mapsto(r,\theta+f(r,z),z)$ compactly supported away from its axis and $0$ such that $\phi_*\eta\ne\eta$ (otherwise local invariance under three linearly independent rotational frames near each point kills every distributional derivative away from $0$, forcing $\eta=0$). For any $\lambda\in(0,1)$, replace $f(r,z)$ by $f(r,z)\chi_j(r)$, where smooth periodic radial stripes of period $1/j$ take value $1$ on fraction $\to\lambda$ and $0$ on fraction $\to 1-\lambda$ with vanishing transition fraction. These remain time-one maps of compact solenoidal angular fields; their pushforwards of $\eta$ converge weakly on a fixed compact set to $(1-\lambda)\eta+\lambda\phi_*\eta$. By continuity,~\eqref{eq:S6} holds for all $\lambda\in[0,1]$. The left-hand side is a polynomial in $\lambda$ of exact degree $p+2$ (degree $4$ when $p=2$), since its leading coefficient is $2^{-z_{l_+}}V_{l_+}(\phi_*\eta-\eta)>0$ (because $\phi_*\eta-\eta$ is a nonzero compactly supported zero-mass measure). The right-hand side has degree at most $p-2$ (constant $d$ when $p=2$), a contradiction. Thus $G(\eta)>0$ for every nonzero density $\eta\in L^2(e^{2c|x|^\gamma}dx)$.

\emph{How strictness survives iteration: weighted compactness and Ces\`aro telescoping.}---A single-scale strict gap $G(\eta)>0$ does not automatically survive arbitrarily many dyadic rescalings, because the normalized margin could erode along iterations. To prevent loss of margin, fix a nonzero compact smooth mean-zero density $g$, set $Z_k=Y_{2^k}(g)$ and $w(x)=|x|^\gamma$, and establish weighted density tightness: for some $c>0$ independent of $k$,
\begin{equation*}
\sup_{k\ge 2}\,2^{k z_p}\E\bigl[\|Z_k\|_{L^2(e^{2cw}dx)}^p\bigr]<\infty,
\tag{S7}\label{eq:S7}
\end{equation*}
taking the norm of a nondensity as $+\infty$. Indeed, by~\eqref{eq:S2} and~\eqref{eq:P12}, the tensor density $m_k=T_{2^k}^{[p]}g^{\otimes p}$ has weighted norm $\|m_k\|_a=O(2^{-k z_p})$. Factoring out the final step $T_2$ ($B=2^\gamma$, $t=B-1$), symmetry, kernel Cauchy--Schwarz via~(B20) in Sec.~S1, and the negative exponential transform~\eqref{eq:B7} with H\"older's inequality yield the pointwise bound
\[\begin{aligned}|m_k(y)|&\le C\|m_{k-1}\|_a\bigl(P_t e^{-2aW}(2y)\bigr)^{1/2}\\&\le C'2^{-k z_p}e^{-\tilde{a}W(y)},\end{aligned}\]
where $\tilde{a}=aB/(1+2pa\gamma^2 t)>0$. Mollifying the random measure $Z_k$ at radius $\epsilon<1$ by a smooth compact nonnegative kernel of unit mass expresses the expected $p$th power of its weighted $L^2$ norm as the integral over $p/2$ points (one point at $p=2$) of the separately mollified $m_k$ with arguments repeated in pairs, avoiding any diagonal trace of an arbitrary $L^2$ tensor. Since $w(y+h)\ge c_1 w(y)-C_1$ for $|h|\le 1$, choosing $c>0$ sufficiently small yields a bound uniform in $\epsilon$ and $k$; weak lower semicontinuity of the extended density norm and Fatou's lemma prove~\eqref{eq:S7}.

Now equip the space $L^2(e^{2cw}dx)$ with norm $\|\cdot\|$, and let $\mathcal{B}$ be its weakly compact, metrizable closed unit ball of zero-mass densities. Define finite positive Borel measures on $\mathcal{B}$ by
\[\nu_k=2^{k z_p}\E\bigl[\|Z_k\|^p\,\delta_{Z_k/\|Z_k\|}\bigr]\qquad (k\ge 2),\]
omitting the event $Z_k=0$. By~\eqref{eq:S7}, $\sup_{k\ge 2}\nu_k(\mathcal{B})<\infty$. Every $\eta\in\mathcal{B}$ has uniformly bounded polynomial absolute moments by Cauchy--Schwarz against $e^{2cw}$, so $V_p$, $H$, and $G$ are weakly continuous and bounded on $\mathcal{B}$ (Supplemental Material, Sec.~S3). Using degree-$p$ homogeneity of $H$ and $G$ and $Y_2(Z_k)\stackrel{d}{=}Z_{k+1}$, we rearrange $\nu_k(G)=2^{k z_p}\E[2^{-q}H(Z_k)-H(Z_{k+1})]$ into the exact identity
\begin{multline*}
2^{z_p}\nu_k(G)=(2^{z_p-q}-1)\nu_k(H)\\
+\Bigl(2^{k z_p}\E[H(Z_k)]-2^{(k+1)z_p}\E[H(Z_{k+1})]\Bigr).
\end{multline*}
Form the Ces\`aro averages $\bar\nu_K=K^{-1}\sum_{k=2}^{K+1}\nu_k$. Since $0\le 2^{k z_p}\E[H(Z_k)]=\nu_k(H)\le\|H\|_{C(\mathcal{B})}\sup_j\nu_j(\mathcal{B})<\infty$, the telescoping boundary term vanishes as $O(1/K)$ when $K\to\infty$. Meanwhile, by~\eqref{eq:S4} and homogeneity, $\nu_k(V_p)=2^{k z_p}\E[V_p(Z_k)]=V_p(g)>0$ for every $k\ge 2$, hence $\bar\nu_K(V_p)=V_p(g)$. Passing to a weakly convergent subsequence $\bar\nu_{K_m}\to\bar\nu$ on $\mathcal{B}$ yields
\[2^{z_p}\bar\nu(G)=(2^{z_p-q}-1)\bar\nu(H),\qquad \bar\nu(V_p)=V_p(g)>0.\]
Because $V_p(0)=0$, the second identity forces $\bar\nu(\mathcal{B}\setminus\{0\})>0$. On $\mathcal{B}\setminus\{0\}$ both $G(\eta)>0$ and $H(\eta)>0$ strictly; consequently $\bar\nu(G)>0$ and $\bar\nu(H)>0$. The first identity immediately forces $2^{z_p-q}-1>0$, i.e.,
\[z_p>\frac{z_{p-2}+z_{p+2}}{2}\qquad (p=2,4,6,\ldots).\]

This single inequality produces every strict exponent relation at once. For $p=2$ (with $z_0=0$ and $z_2=\gamma$), it yields $z_4<2\gamma$. Setting $g_n=z_{2n+2}-z_{2n}$ (with $g_0=\gamma$), it states $g_n<g_{n-1}$ for all $n\ge 1$. No slope $g_{n_0}$ can be nonpositive: if $g_{n_0}\le 0$, then strict decrease gives $g_m\le g_{n_0+1}<0$ for all $m>n_0$, forcing $z_{2M}\to -\infty$ as $M\to\infty$, contradicting $z_{2M}>0$. Therefore $0<g_{n+1}<g_n<\gamma$ for all $n\ge 1$, giving $z_{2n}<n\gamma$ for all $n\ge 2$, $\gamma<z_4<2\gamma$, and $(n-1)(2\gamma-z_4)<n\gamma-z_{2n}<(n-1)\gamma$ for all $n>2$.

\subsection{Summing all forcing ages}
\label{sec:ages}

It remains to show that the strict spectral margin $n\gamma-z_p>0$ survives summation over all forcing ages, identifying $z_p$ with the physical steady-state exponent $\zeta_p$ and producing the pure power law~\eqref{eq:B3}. Fix $p=2n\ge 4$ in unit variables, let $M(r)=S_p(r)/(p-1)!!$, and denote by $M_{<h}(r)$ and $M_{\ge h}(r)$ the $n$th conditional-variance moments over forcing ages $[0,h)$ and $[h,\infty)$, respectively.

For $0<r\le l\le 1$, set $t_i=r^\gamma(2^{i\gamma}-1)$ ($i\ge 0$). By~\eqref{eq:B9}, at age $t_i$ the dipole tensor evolves to $D_{r 2^i}T_{2^i}d_e^{[p]}$. On each dyadic block $[t_i,t_{i+1}]$ of duration $\Delta t_i=(2^\gamma-1)(r 2^i)^\gamma$, Eq.~\eqref{eq:B10} gives $\|B_{n,\Delta t_i}\|_\infty\le(\Delta t_i)^n$. Because $D_{r 2^i}$ preserves total variation and~\eqref{eq:P13} (with $j=0$, since the leading eigenvalue is simple) bounds $\|T_{2^i}d_e^{[p]}\|_{L^1}\le C 2^{-i z_p}$ for $i\ge 1$ (while $\|d_e^{[p]}\|_\TV=2^p$ at $i=0$), the block variance moment is bounded by
\begin{equation*}
M_{[t_i,t_{i+1}]}(r)\le C(r 2^i)^{n\gamma}2^{-i z_p}.
\tag{B31}\label{eq:B31}
\end{equation*}
Split at $h=l^\gamma-r^\gamma$. By~\eqref{eq:B9}--\eqref{eq:B11}, the old-age contribution obeys the exact shift identity
\begin{equation*}
r^{-z_p}M_{\ge h}(r)=l^{-z_p}B_n\bigl(D_l\bigl[(l/r)^{z_p}T_{l/r}d_e^{[p]}\bigr]\bigr).
\tag{P14}\label{eq:P14}
\end{equation*}
On $[0,h)$, covering the final partial block by a full block up to $k_l=\lfloor\log_2(l/r)\rfloor$, Minkowski's inequality on the nonnegative conditional variance and~\eqref{eq:B31} give $M_{<h}(r)^{1/n}\le C r^\gamma\sum_{i=0}^{k_l}2^{i(\gamma-z_p/n)}$. Because $\gamma-z_p/n>0$ strictly from Sec.~\ref{sec:concavity}, this geometric series is dominated by its top term $i=k_l$, yielding
\begin{equation*}
\begin{split}
0&\le r^{-z_p/n}\bigl(M(r)^{1/n}-M_{\ge h}(r)^{1/n}\bigr)\\
&\le r^{-z_p/n}M_{<h}(r)^{1/n}\le C l^{\gamma-z_p/n},
\end{split}
\tag{P15}\label{eq:P15}
\end{equation*}
with $C$ independent of $l,r$.

For any $l\in(0,1]$, the continuous functional $\Lambda^{(l)}(\mu)=B_n(D_l\mu)$ lies in $K^*$ and is nonzero: choosing a compact smooth mean-zero $g$ whose dilated Fourier transform $\widehat{g}(lk)$ does not vanish identically on the open positive spectral band of $C$, the nonnegative ordered-gap integrand of $B_n(D_l g^{\otimes p})$ is strictly positive at zero gaps and continuous there, so $\Lambda^{(l)}(g^{\otimes p})>0$. Because $\mu_*$ spans the leading ray, our positivity lemma from Sec.~\ref{sec:spectral} gives $B_n(D_l\mu_*)>0$, so
\[A(l):=\bigl[l^{-z_p}B_n(D_l\mu_*)\bigr]^{1/n}>0.\]
For fixed $l$, letting $r\downarrow 0$ in~\eqref{eq:P13}--\eqref{eq:P15} and using~(B13) in Sec.~S1 traps $\liminf$ and $\limsup$ of $r^{-z_p/n}M(r)^{1/n}$ between $A(l)$ and $A(l)+C l^{\gamma-z_p/n}$. Letting $l\downarrow 0$ proves existence of a common limit $A_*\in[A(1),A(1)+C]\subset(0,\infty)$ satisfying
\begin{equation*}
0\le A_*-A(l)\le C l^{\gamma-z_p/n},\qquad K_p(C,\xi)=(p-1)!!\,A_*^n.
\tag{P16}\label{eq:P16}
\end{equation*}
Finally, for $l/r\ge 2$, combining~\eqref{eq:P13} with~(B13) in Sec.~S1 yields $|r^{-z_p}M_{\ge h}(r)-A(l)^n|\le C l^{-z_p}(r/l)^\sigma$. Using $|x^{1/n}-y^{1/n}|\le|x-y|^{1/n}$ on nonnegative reals together with~\eqref{eq:P15}--\eqref{eq:P16} gives
\[|r^{-z_p/n}M(r)^{1/n}-A_*|\le C\bigl[l^{\gamma-z_p/n}+l^{-z_p/n}(r/l)^{\sigma/n}\bigr].\]
Optimizing at $l=r^{\sigma/(n\gamma+\sigma)}$ yields~\eqref{eq:B3} with $\zeta_p=z_p$ and positive remainder exponent
\begin{equation*}
\omega_p=\frac{\sigma(n\gamma-z_p)}{n(n\gamma+\sigma)}>0.
\tag{P17}\label{eq:P17}
\end{equation*}
Raising the bounded root to the $n$th power preserves this error order and restores the dimensional factor $(L^\gamma/A)^n$. This identifies $\zeta_p=z_p$ across all even orders and completes the proof of Theorem~\ref{thm:main} (Supplemental Material, Sec.~S4).

\section{Computing the exponents}
\label{sec:numerics}

\emph{Controlled evaluation.}---For a fixed order, Sec.~S5 constructs finite-rank approximants $F_\epsilon$ with operator-norm error at most $\epsilon$. Collision tubes have small heat mass; primal and flux residuals control the remaining heat entries. On circles of radii $d<l<u$ require the smallest singular value of $wI-F_\epsilon$ to exceed the error, and exterior eigenvalue counts $1,1,0$. Homotopy transfers those counts to the full operator. Thus $l<\rho_p<u$, and $0<\sigma<\log_2(l/d)$ works in~\eqref{eq:P12}. Compactness and simplicity ensure termination at any prescribed exponent accuracy. Norm continuity after conjugation gives one continuous leading branch; on compact roughness intervals and for a finite set of orders the spectral and concavity gaps have positive minima.

At the rough endpoint $\xi\downarrow 0$, excluding collisions reduces the limiting dynamics at fixed even order $p=2n$ to a Gaussian heat map; testing on rotation-invariant symmetric degree-$p$ polynomials (with intra-pair and cross-pair coefficients $1/2$ and $1/10$) recovers the perturbative scaling~\cite{GawedzkiKupiainen1995,BernardGawedzkiKupiainen1996}
\[\Delta_{2n}(\xi)=\frac{2n(n-1)}{5}\xi+o(\xi)\qquad (\xi\downarrow 0),\]
in particular $\Delta_4=4\xi/5+o(\xi)$ (Sec.~S6). Rubtsov obtains the same coefficient with an $O(\xi^2)$ remainder~\cite[Thm.~1.5, Eq.~(1.10)]{RubtsovScaling}. As $\xi\uparrow2$, Theorem~\ref{thm:main} gives $0<\Delta_{2n}<(n-1)(2-\xi)$ for $n\ge2$. Every such anomaly therefore has a positive maximum in the interior.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{curve.pdf}
\caption{(a) Fourth-order anomaly. The line joins 91 shape estimates passing the numerical screens; the diamond marks the fitted peak. Circles show the three-dimensional data of Frisch \emph{et al.}~\cite{Frisch1999}, Fig.~8, with their local-slope bars. (b) Each series uses the same paths for all four windows, with a step weight and $\xi=1.25$. The controls halve the integration step or reduce the starting pair clock by a factor of 20 and extend the horizon by a factor of 16. Points are offset horizontally for clarity. Bars are one Monte Carlo standard error.}
\label{fig:curve}
\end{figure*}

\emph{Fourth-order shape selection and numerical curve.}---Although the finite-rank evaluation framework of Sec.~S5 applies at every fixed even order, we compute the numerical curve at fourth order ($p=4$). In the unprojected translation-removed four-particle geometry (Supplemental Material, Sec.~S6), the physical scaling degree $\zeta_4$ is characterized as the least real degree $q\in[\gamma,2\gamma)$ admitting a permutation- and $O(3)$-invariant harmonic generalized chain, regular under the $\kappa\downarrow 0$ entrance law, whose fourth-increment observable satisfies
\[\mathcal{I}f=2f_{40}-8f_{31}+6f_{22}\ne 0.\]
Here $f_{ij}$ means $i$ particles at one endpoint and $j$ at the other. The anchored spectrum bounds the degree of any visible chain from below, while continuous logarithmic time averaging of positive observables selects a real block whose higher time derivatives vanish by cylinder energy iteration for $q<2\gamma$, leaving at most an affine time dependence and an invariant regular chain. Crucially, the leading nonzero logarithmic coefficient---even if itself invisible---supplies an ordinary angular kernel at degree $q$ (with adjoint degree $-7-\xi-q$). Excluding \emph{all} ordinary angular kernels on a boundary, combined with a strict starting bound and continuity, permits continuation of spectral bounds, whereas simplicity in $E_4$ alone does not rule out generalized chains in the unprojected shape space.

Figure~\ref{fig:curve}(a) joins the 91 nodes that passed the numerical screens. The rightmost lies at $\xi=1.775$ after a change of shape coordinates; 19 nodes remain unresolved and six were not sampled. Two sampling and basis designs give peak medians $(0.894684,0.387433)$ and $(0.894614,0.387438)$. The spread over truncations, samples and fit choices ($0.89368$--$0.89629$ in location and $0.38713$--$0.38759$ in height) measures sensitivity. The data share samples and leave uniqueness open.

\emph{Angular exclusions.}---A separate calculation tests for kernels of the continuous angular equation, including contributions from outside the truncation (Sec.~S6). Conditional on the numerical exclusion bounds tabulated there, $0.3835<\Delta_4(0.9)<0.392$, and all global maximizers lie in $(0.7525,1.6165)$. This is much coarser than the fitted peak. At $\xi=1.25$ the corresponding interval $(0.0000337,0.520)$ accommodates both $0.310$ and the shape estimate $0.338004$. Conversely, at $\xi=0.20$ an unenriched degree-14 estimate $0.150163$ lies outside the angular interval $(0.151634,0.151905)$. Small matrix residuals alone cannot resolve the physical exponent.
\section{What a finite window measures}
\label{sec:simulations}

Frisch and collaborators~\cite{Frisch1998,Frisch1999} varied the injection length $L$ at fixed separation $r$ in three-dimensional simulations. We use four-tracer Monte Carlo calculations to separate the response to the fitted interval from the limiting exponent. Their step weight has a Fourier transform of both signs. It defines an integrable diagnostic; for a forcing in the theorem's class we also use the normalized negative Laplacian of a Gaussian (Sec.~S7).

\begin{table*}[t]
\caption{Three-dimensional step diagnostic at $r=0.027$. The reference-line slope, equal-weight marker refit, and summary point come from Figs.~2--4 and 8 of Ref.~\cite{Frisch1999}. New runs use the marker abscissae: zero diffusivity with a small positive initial pair clock, or nominal diffusivity with coincident starts. The last two columns give one sampling standard error in parentheses, in units of the last digits.}
\label{tab:history}
\begin{ruledtabular}
\begin{tabular}{cccccccc}
$\xi$ & Segment ($L/r$) & Line & Count & Refit & Summary & Zero diffusivity & Nominal \\
\hline
$0.20$ & $1.002\text{--}4.637$ & $0.15846$ & $33$ & $0.16951$ & $0.152\pm 0.015$ & $0.16129(659)$ & $0.11754(1100)$ \\
$0.90$ & $1.018\text{--}10.43$ & $0.35960$ & $49$ & $0.36175$ & $0.370\pm 0.020$ & $0.38579(268)$ & $0.37883(455)$ \\
$1.75$ & $22.27\text{--}1846.59$ & $0.11354$ & $48$ & $0.11443$ & $0.114\pm 0.015$ & $0.11697(44)$ & $0.12219(66)$ \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\emph{Matching the abscissae.}---We recovered marker centers within the horizontal limits of the published reference lines and interpolated our log means to the same log abscissae (Table~\ref{tab:history}). The 1998 and 1999 plots share data. The older bars measure octave-to-octave slope fluctuations, whereas ours propagate correlated block means.

\begin{enumerate}
\item \emph{At $\xi=1.75$:} Independently computed degree-$13$ angular shape responses evaluated at the 48 recovered marker positions (zero diffusivity, $\epsilon=0.01$) yield $0.11663\text{--}0.11672$, closely matching our zero-diffusivity tracer slope ($0.11697\pm 0.00044$), whereas their leading asymptotic poles lie at $0.13630\text{--}0.13644$. Thus the finite-window response loses approximately $0.0197$ relative to the asymptotic pole, explaining most of the gap between the pole ($\approx 0.1364$) and the published marker fit ($0.11443$; summary $0.114\pm 0.015$) \emph{under that zero-diffusivity, small-initial-clock protocol only}. Adding the published nominal diffusivity and coincident start instead raises the window slope to $0.12219\pm 0.00066$, leaving the residual downward difference unexplained.
\item \emph{At $\xi=0.20$:} Our nominal run falls $0.05197$ below the marker refit. Moving from the zero-diffusivity protocol to nominal diffusion and coincident starts changes our slope by $-0.04375\pm0.01282$. The pair diffusivity in separation units is $\kappa/r^\xi=0.509$, despite a dissipation length much smaller than $r$. This protocol sensitivity is large, but the historical calculation itself specifies the nominal diffusion. The residual between nominal calculations remains unexplained.
\item \emph{At $\xi=0.90$:} The shape estimate $0.387418$ falls within the historical summary band $0.370\pm0.020$, which overlaps only part of the angular interval. The nominal finite-window result exceeds the marker refit by $0.01708$.
\end{enumerate}

\begin{table}[t]
\caption{Slopes at $\xi=1.25$ on the same 9,830,400 paths. The smooth columns show the numerator and flatness slopes. Parentheses give one sampling standard error in the last digits.}
\label{tab:windows}
\begin{ruledtabular}
\begin{tabular}{cccc}
$L/r$ & Step & Smooth num. & Smooth flat. \\
\hline
$1\text{--}8$ & $0.30890(20)$ & $0.37113(15)$ & $0.26373(15)$ \\
$2\text{--}16$ & $0.32398(40)$ & $0.33285(31)$ & $0.30465(31)$ \\
$4\text{--}32$ & $0.33206(94)$ & $0.33126(71)$ & $0.32412(71)$ \\
$8\text{--}64$ & $0.33691(216)$ & $0.33539(163)$ & $0.33360(163)$ \\
$16\text{--}64$ & $0.33885(322)$ & $0.33758(239)$ & $0.33689(239)$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

\emph{Same-path scale-window measurement at $\xi=1.25$.}---Unlike $\xi=0.20,0.90,1.75$, the historical summary point near $0.310$ at $\xi=1.25$ (versus our shape estimate $0.338004$) lacks a published individual $S_4(L)$ plot specifying its abscissae, regression weights, or diffusivity. To measure the finite-window effect cleanly without importing any spectral root or eigenfunction, we simulate four-tracer relative diffusion at unit separation ($r=1$, zero velocity cutoff, zero diffusivity), using an exact pair-Poisson solution to integrate out the independent product part of $S_4$, all three pairings, signed start strata $(2,-8,6)$, and equal-weight log-log regressions on half-octave grids (Supplemental Material, Sec.~S7).

On the main ensemble, shifting the fit from $1$--$8$ to $8$--$64$ raises the slope by $0.02801\pm0.00215$ (Table~\ref{tab:windows}, Fig.~\ref{fig:curve}). The independent half-step and modified entrance/horizon controls give $0.02493\pm0.00408$ and $0.02586\pm0.00430$. The projected angular response predicts $0.30896$ and $0.33467$ in the two windows without fitting tracer amplitudes. For the smooth source the flatness slope reaches $0.33689\pm0.00239$ over $16$--$64$. The measured window shift is as large as the historical discrepancy. The original fit interval at this roughness is unknown.

The effect varies with roughness. At $\xi=1.1$ the short-window slope $0.35347$ is close to the historical center $0.350$; at $1.5$ the $4$--$32$ slope $0.23298$ is close to $0.235$. At $\xi=1$ the value near $0.350$ of Gat, Procaccia and Zeitak~\cite{Gat1998} measures scale-crossing shape relaxation. Our forced slope $0.37822\pm0.00454$ on $2$--$16$ is closer to the shape estimate $0.38280$, but changing the injection window does not test the scale-crossing algorithm.

\section{Temperature fluctuations in real flows}
\label{sec:experiments}

We turn finally to external real-fluid observations. Because Navier--Stokes turbulence has finite velocity correlation times, finite Reynolds and P\'eclet numbers, non-Gaussian velocity statistics, and (in atmospheric surface layers) buoyancy coupling, comparing laboratory and field temperature measurements against the white-in-time Kraichnan model tests how much of real passive-scalar intermittency the model captures rather than assuming exact equivalence.

\begin{table*}[t]
\caption{Comparison of four paired published temperature structure-function records~\cite{GylfasonWarhaft2004,Schmitt1996,Aivalis2002} with Kraichnan fourth-order numerical shape predictions calibrated solely from second order ($\xi_{\rm eff}=2-s$). Local notation: $s=\zeta_2^{\mathrm{obs}}$, $t=\zeta_4^{\mathrm{obs}}$, $d=2s-t$, $\widehat{d}=D(2-s)$, $\widehat{t}=2s-\widehat{d}$, and $e=\widehat{d}-d=t-\widehat{t}$. Stress ranges vary printed $s$ and $t$ independently by up to $\pm 0.01$ with recalibration (a chosen sensitivity scale, not a statistical confidence interval). Holding $\xi=4/3$ fixed gives $D(4/3)=0.31364$, reducing the deficits by only $0.0087$ ($s=0.64$) or $0.0053$ ($s=0.65$).}
\label{tab:experiments}
\begin{ruledtabular}
\begin{tabular}{lccccccc}
Record and setting & $s$ & $t$ & $\widehat{t}$ & $d$ & $\widehat{d}$ & $100e/d$ & Stress range for $e$ \\
\hline
GW04-F7, active-grid wind tunnel~\cite{GylfasonWarhaft2004} & $0.640$ & $0.940$ & $0.975$ & $0.340$ & $0.305$ & $-10.3\%$ & $[-0.0617,-0.0084]$ \\
SSLB96-T1, pine forest ($15\text{ cm}$ path)~\cite{Schmitt1996} & $0.64$ & $0.95$ & $0.975$ & $0.33$ & $0.305$ & $-7.6\%$ & $[-0.0517,+0.0016]$ \\
ASTKB02-a, Utah salt flats ($1.75\text{ m}$)~\cite{Aivalis2002} & $0.65$ & $0.91$ & $0.992$ & $0.39$ & $0.308$ & $-20.9\%$ & $[-0.1085,-0.0550]$ \\
ASTKB02-b, beach ($1.40\text{ m}$)~\cite{Aivalis2002} & $0.65$ & $0.93$ & $0.992$ & $0.37$ & $0.308$ & $-16.7\%$ & $[-0.0885,-0.0350]$ \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\emph{Four paired absolute temperature anomalies.}---In this section only, denote the observed second- and fourth-order temperature increment exponents within the same record by $s=\zeta_2^{\mathrm{obs}}$ and $t=\zeta_4^{\mathrm{obs}}$, and the observed fourth-order anomaly by $d=2s-t$. Using the exact second-order law of the model, we fix one effective parameter solely from second order, $\xi_{\mathrm{eff}}=2-s$, without using any fourth-order input. This matches a scalar statistic rather than directly measuring laboratory velocity roughness. Letting $D(\xi)$ denote the piecewise-linear interpolant of our resolved numerical fourth-order shape anomalies (numerical estimates outside the narrow conditional continuum brackets at $0.20$ and $0.90$), the matched predictions and signed discrepancy are
\[\widehat{d}=D(2-s),\qquad \widehat{t}=2s-\widehat{d},\qquad e=\widehat{d}-d=t-\widehat{t}.\]
Specifically, $s=0.64$ ($\xi_{\mathrm{eff}}=1.36$) interpolates nodes $1.350$ and $1.375$ with weights $0.6$ and $0.4$ to give $\widehat{d}=0.304972$ ($\widehat{t}=0.975028$), while $s=0.65$ ($\xi_{\mathrm{eff}}=1.35$) uses a computed node directly to give $\widehat{d}=0.308313$ ($\widehat{t}=0.991687$).

We assemble four paired absolute records of ordinary scalar increments from three primary experimental publications (Table~\ref{tab:experiments} and Fig.~\ref{fig:comparison}): longitudinal active-grid compensated temperature exponents with a mean transverse gradient from Gylfason and Warhaft (GW04-F7; Fig.~7 of Ref.~\cite{GylfasonWarhaft2004}); near-neutral atmospheric profiles over a pine forest from Schmitt \emph{et al.} (SSLB96-T1; Table~I of Ref.~\cite{Schmitt1996}); and smaller-scale inertial-range slopes (excluding larger-scale buoyancy ranges) over Utah salt flats and an East Haven beach from Aivalis \emph{et al.} (ASTKB02-a/b; Figs.~2--5 of Ref.~\cite{Aivalis2002}, noting that both panels come from one study and are not independent papers).

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{comparison.pdf}
\caption{Matched fourth-order anomalies. The horizontal segments connect observations (circles) to the model estimates (squares) at the measured second-order exponent. The dashed line fixes $\xi=4/3$ for all four records. See Table~\ref{tab:experiments} for measurement conditions and sensitivity.}
\label{fig:comparison}
\end{figure}

In all four paired records, the observed anomaly $d$ exceeds the matched Kraichnan estimate $\widehat{d}$, with central signed discrepancies $e\approx -0.0350,-0.0250,-0.0817,-0.0617$, corresponding to relative anomaly shortfalls $100e/d$ of $-7.6\%$ to $-20.9\%$ (equivalently, predicted $\widehat{t}$ lies above observed $t$). Independently perturbing each printed $s,t$ by up to $\pm 0.01$ and recalibrating $\xi_{\mathrm{eff}}$ produces the stress ranges in Table~\ref{tab:experiments}; the pine-forest difference can change sign under this chosen sensitivity scale, whereas paired fitting covariances are unavailable from the published tables, preventing a formal statistical test of total compatibility. Notably, all four records cluster within $\xi_{\mathrm{eff}}\in[1.35,1.36]$, far from the model peak near $0.895$, and at the same printed $s=0.65$ the two sites of Ref.~\cite{Aivalis2002} already differ in $d$ by $0.02$---six times the predicted change between $s=0.64$ and $0.65$. Holding the model fixed instead at the Kolmogorov dimensional reference $\xi=4/3$ gives $D(4/3)=0.31364$, which lies closer to all four observations yet reduces the paired deficits by only $0.0087$ (at $s=0.64$) or $0.0053$ (at $s=0.65$), leaving material offsets of $0.016\text{--}0.076$.

\emph{Separate low-temperature helium relative-exponent check.}---A fourth laboratory study by Moisy \emph{et al.}~\cite{Moisy2001} in low-temperature helium between co-rotating and counter-rotating disks ($R_\lambda=280,650$) reports absolute second-order slopes spanning $s\approx 0.45\text{--}0.65$ and plots relative exponents $\zeta_p/\zeta_2$ (Fig.~3 of Ref.~\cite{Moisy2001}), yielding $\zeta_4/\zeta_2\approx 1.6$ visually at fourth order without tabulating matched absolute pairs per symbol. Keeping this ratio strictly separate from Table~\ref{tab:experiments}, scanning $s\in[0.45,0.65]$ in our Kraichnan curve gives $2-D(2-s)/s\in[1.485,1.526]$. Thus the observed central relative ratio lies \emph{above} the model range, meaning the observed central relative anomaly $2-\zeta_4/\zeta_2\approx 0.4$ is \emph{smaller} than predicted ($0.474\text{--}0.515$)---opposite in sign to the four absolute temperature deficits above, subject to plotting and reading uncertainties.

\emph{Higher-order steps, DNS, and steep-gradient geometry.}---The discrete even-order steps $\zeta_{2n+2}-\zeta_{2n}$ of the four temperature records are positive and decreasing at their printed central values: $0.300,0.175,0.133,0.101$ from orders $2$ through $10$ in GW04-F7~\cite{GylfasonWarhaft2004}, and $(0.31,0.18)$, $(0.26,0.09)$, and $(0.28,0.17)$ from orders $2$ through $6$ in SSLB96-T1~\cite{Schmitt1996} and ASTKB02-a/b~\cite{Aivalis2002}. While consistent in direction with Eq.~\eqref{eq:S1}, non-strict concavity is also constrained by general moment inequalities, joint error covariances are unavailable to confirm strictness experimentally, and our numerical comparison stops at fourth order. In real-fluid three-dimensional Navier--Stokes DNS~\cite{Iyer2018} and recent pipe-flow experiments~\cite{LiXuHe2026}, high-order scalar structure functions exhibit near-saturation linked to the geometry of steep scalar-gradient cliffs. Theorem~\ref{thm:main} excludes an exact plateau starting at any finite even order in the Kraichnan model. A finite limiting exponent requires only that the positive steps be summable.

\section{Discussion and Outlook}
\label{sec:discussion}

Intermittency at every fixed even order is compatible with nearly equal successive exponents. The strict inequality comes from common rearrangements of the particle cloud, and survives iteration because the normalized clouds retain positive weight away from zero. Its size need not be uniform in the order.
D'Ambrosio~\cite[Thm.~1, Eq.~(3)]{DAmbrosio2026} proved that $\zeta_{2n}$ approaches a finite ceiling for $1<\xi<2$ and diverges for $0<\xi\le1$. Thus $\rho_\infty=\lim_{n\to\infty}2^{-\zeta_{2n}}$ is positive exactly when $\xi>1$. Starting from the fixed-order theorem of \href{https://doi.org/10.5281/zenodo.25820352}{v1.1.0}, the subsequent three-dimensional analysis~\cite[Thm.~1]{WenSaturation} gives the growth rates and the crossover near $\xi=1$.

Computing controlled nonperturbative curves at orders $p=6,8,\ldots$ via the finite-rank framework of Sec.~S5 will enable direct quantitative tests of higher-order anomalies. Other directions include adapting this framework to noninteger orders, general multipoint geometries and time-correlated velocities.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing computing resources for the tracer and spectral calculations and high-performance AI infrastructure services. The \href{https://zenodo.org/records/25855875/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25855875}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}